\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\T}{^{\top}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\be}{\bar e}

\title[Accurate traces without a common record]{Many accurate traces need not add up\\ to one written record}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Suppose that every question on a list about a quantum particle can be answered almost perfectly from each of many separate traces of the particle. Must there be one written record, made before the question is chosen, that answers them all nearly as well? We show that the answer is no. For all integers $r,a\ge2$ and all $\eps,\gamma>0$ we construct a finite-dimensional particle, an isometric encoding into $r$ interchangeable traces, and a finite list of projective questions with $a$ answers. For every preparation of the particle, each trace, read by itself with a projective measurement that depends only on the question, reproduces the probability of every set of answers with an error less than $\eps$. A record is the classical outcome of one measurement of one copy of the particle, with finitely many possible outcomes, made before the question is known. The answer may depend on it, on the question and on chance. On fixed preparations whose direct answer is certain, every record is correct with probability less than $1/a+\gamma$, on average over uniformly chosen question indices and answers. Its error is greater than $1-1/a-\gamma$ for some question and some pure preparation whose direct answer is certain. Uniform guessing has error at most $1-1/a$. So $1-1/a$ is the best guarantee that holds for all examples. It is a supremum that no single finite example attains. It was known that perfect traces force a common record, and that enough traces force a good one if the dimension of the particle is fixed. All theorems and the corollary have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

Light that is scattered by a particle can carry many traces of its state. Suppose that each question on a list can be answered reliably from each of these traces. Must there be a single written record that answers all the questions nearly as well? The record has to be made before the question is chosen, and it has to reproduce the probabilities of a direct test for every preparation of the particle.

The answer is no, and nothing better than guessing can be guaranteed. For every number $r\ge2$ of traces, every number $a\ge2$ of possible answers and all $\eps,\gamma>0$ there are examples in which every trace answers every question on a finite list with an error less than $\eps$, while every record has an error greater than $1-1/a-\gamma$. A record that ignores the particle and guesses has error at most $1-1/a$. The traces are read one at a time, the record is made from one copy of the particle, and only classical information is stored. The precise statements are Theorems~\ref{thm:main} and~\ref{thm:guess} and Corollary~\ref{cor:sup}.

\subsection*{Why one would ask, and what was known}
Quantum Darwinism explains the emergence of classical reality by redundancy: observers look at different parts of the environment of a system, and what is recorded in many parts becomes objective (see~\cite{BPH15}). If redundancy alone forced a common record, then many observers who can each check every answer would share one classical description of the system. Two known facts point in this direction. Perfect traces force a common record, and so do sufficiently many good traces if the dimension of the particle is fixed.

\emph{Perfect traces.} If each question can be read without error from two traces, then there is a common record without error. Indeed, reading one question from one trace and another question from another trace is a joint measurement of two projective measurements. So these commute~\cite[Proposition~8]{HRS08}, and the products of their projections form a common measurement. B\'eny~\cite[p.~3]{Ben08} states this consequence of redundancy and refers to joint work with Kempf and Kribs~\cite{BKK07}.

\emph{Fixed dimension.} Qi and Ranard~\cite[Theorem~1]{QR21} show for every channel with many outputs that, outside an excluded set of outputs, every single output is described approximately by one and the same measurement of the input, followed by a preparation that depends on the output. The size of the excluded set is bounded in terms of the dimension of the input and the accuracy. So if this dimension is fixed and each question can be read with error $\eps$ from sufficiently many traces, then there is a record with an error close to $\eps$. An earlier theorem of this kind is due to Brand\~ao, Piani and Horodecki~\cite{BPH15}. They note that it cannot hold with a bound independent of the dimension. In their example different parts of the input are sent to different receivers, so nothing is recorded redundantly. Theorem~\ref{thm:main} is about the remaining case, in which the errors are small but positive and the dimension is not bounded.

\subsection*{Other earlier work}
Riedel~\cite{Rie17} describes two incompatible observables that are both recorded with arbitrary redundancy, by means of the generalized Shor code. There the records of one observable overlap those of the other. Here all questions are read from the same $r$ separate traces. Ollivier~\cite{Oll22} treats approximate records. The paper points out that joint measurability of all pairs does not imply joint measurability of the whole collection, and it obtains approximate joint measurability of the whole collection under an additional condition on how the records overlap~\cite[Theorem~2]{Oll22}. Kunjwal, Heunen and Fritz~\cite{KHF14} realize every possible pattern of joint measurability by quantum measurements, which need not be close to projective ones. In our examples any $r$ questions on the list have a common record with error less than $\eps$, since each of them can be read from a trace of its own, but the whole list has none that is much better than guessing. The task of naming the answer after an early measurement, when the question is revealed later, is an instance of state discrimination with post-measurement information, which was introduced by Ballester, Wehner and Winter~\cite{BWW08}.

\subsection*{A question of B\'eny}
For a particle with infinitely many traces, B\'eny~\cite{Ben08} considers the collection $\mathcal I$ of all observables, sharp or not, that can be read exactly from every trace. B\'eny shows that every countable part of $\mathcal I$ is classical, which means that all its members can be simulated by measuring a single observable. For the sharp observables in $\mathcal I$ two traces are enough. The same paper adds~\cite[p.~3]{Ben08}: ``In general we do not know whether or not the assumption of an infinite number of copies is needed to force $\mathcal I$ to be classical.'' The copies in this sentence are our traces. In a thesis of the same year~\cite[Section~5.5.2]{Ben09} B\'eny shows, with an example suggested by A.~Winter, that two copies are not enough. Theorem~\ref{thm:main} shows that no finite number $r$ of traces is enough for all particles. In its notation, the observables with the elements $V^*(T^q_b\otimes I\otimes\dots\otimes I)V$ can be read exactly from each of the $r$ traces, and they are within $\eps$ of the questions $P^q$. If one measurement could simulate them all, then it would give a record with error less than $\eps$, which contradicts~(iv) if $\eps+\gamma\le1-1/a$.

This conclusion alone is much easier, and it already holds for a qubit. Let $\mathcal W=\C^2\oplus\C v$ with a unit vector $v$ orthogonal to $\C^2$, the vacuum. Let $V\colon\C^2\to\mathcal W^{\otimes r}$ send the qubit with equal amplitudes to one of $r$ places, $V\psi=r^{-1/2}\sum_{i=1}^rv^{\otimes(i-1)}\otimes\psi\otimes v^{\otimes(r-i)}$. For every orthonormal basis of $\C^2$, with the projections $P_1$ and $P_2$, the observable with the elements $\frac1rP_1$, $\frac1rP_2$ and $(1-\frac1r)I$ can be read exactly from every place. Suppose that one measurement simulates these observables for $r+1$ bases whose projections are all different. We may assume that its outcome determines the answers for all these bases, as in Remark~\ref{rem:inf} below. If an outcome gives answers other than ``vacuum'' for two of the bases, then its element is bounded by multiples of two different projections of rank one, so it is zero. Hence the elements $\frac1rP_1$ and $\frac1rP_2$ of all $r+1$ bases add up to at most $I$. But their sum is $\frac{r+1}rI$. For $n$ such bases, the bound $\frac1n$ on the efficiency at which the measurements with losses still have a common measurement is known, see Skrzypczyk and Cavalcanti~\cite[Section~VII]{SC15}. These observables are within $\frac1r$ of the trivial question that is always answered by ``vacuum'', and each of their other two answers has probability at most $\frac1r$. By~(i), the questions in Theorem~\ref{thm:main} are not of this kind.

\subsection*{Idea of the proof}
The particle is stored in an array of quantum bits with $rt$ rows, and $t$ rows go to each trace. Some columns form the marker and the others the data. Only states with a large group of symmetries are allowed. The symmetries make it unlikely that a marker looks constant on the rows of one trace but is not constant on all rows. So the readings are accurate. A question is hidden by shifts and signs of the data that are controlled by the marker. Before these are known, the states for different answers look almost the same, by a second-moment bound for Pauli operators.

\section{The model and the results}\label{sec:model}

All spaces are nonzero finite-dimensional complex Hilbert spaces, and $[a]=\{1,\dots,a\}$.

\emph{The particle and the questions.} The particle is described by a space $\cH$. A \emph{preparation} is a positive semidefinite operator $\rho$ on $\cH$ with $\tr\rho=1$. It is pure if $\rho^2=\rho$. A \emph{question} with $a$ answers on a space is a family $P=(P_1,\dots,P_a)$ of orthogonal projections with $P_bP_c=0$ for $b\ne c$ and $\sum_bP_b=I$. The direct test gives the answer $b$ with probability $\tr(\rho P_b)$. An \emph{event} is a set $S\subseteq[a]$ of answers.

\emph{The traces.} An encoding into $r$ traces is an isometry $V\colon\cH\to\cB^{\otimes r}$. The traces are the $r$ factors. A \emph{readout} is a question $T$ on $\cB$. For $1\le i\le r$ let $T_b^{(i)}$ be the operator on $\cB^{\otimes r}$ that acts as $T_b$ on the $i$th factor and as the identity on the others. Reading trace $i$ gives an answer in $S$ with probability $\sum_{b\in S}\tr(V\rho V^*T_b^{(i)})$.

\emph{The record.} Let $(P^q)_{q\in Q}$ be a list of questions with $a$ answers. A \emph{record} consists of positive semidefinite operators $M_k$ on $\cH$, where $k$ runs through a finite set, with $\sum_kM_k=I$, and of numbers $\lambda_q(b|k)\in[0,1]$ with $\sum_b\lambda_q(b|k)=1$ for all $q$ and $k$. One copy of the particle is measured once, before $q$ is known, and the outcome $k$ is written down. Then $q$ is revealed, and the answer $b$ is given with probability $\lambda_q(b|k)$. So the record gives an answer in $S$ with probability $\sum_{b\in S}\sum_k\lambda_q(b|k)\tr(\rho M_k)$. The measurement can be any measurement of the particle. This includes joint measurements of all traces.

\emph{The error} of a reading or of a record for given $q$, $\rho$ and $S$ is the absolute difference between its probability of an answer in $S$ and the probability $\sum_{b\in S}\tr(\rho P_b^q)$ in the direct test. For $a=2$, the largest error over all $\rho$ and $S$ is the operator norm of the difference of the operators that belong to the answer $1$.

\begin{theorem}\label{thm:main}
Let $r\ge2$ and $a\ge2$ be integers and let $\eps,\gamma>0$. There are spaces $\cH$ and $\cB$, a finite nonempty set $Q$, an isometry $V\colon\cH\to\cB^{\otimes r}$ whose values are invariant under all permutations of the $r$ factors, and for every $q\in Q$ a question $P^q$ on $\cH$ and a readout $T^q$ on $\cB$ with $a$ answers each and preparations $\sigma^q_1,\dots,\sigma^q_a$ on $\cH$, with the following properties.
\begin{enumerate}
\item[(i)] For all $q$ and $b$, the direct test of $q$ on $\sigma_b^q$ gives the answer $b$ with probability $1$.
\item[(ii)] For all $q$, all traces $i$, all preparations $\rho$ and all events $S$,
\[
\Bigl|\sum_{b\in S}\tr\bigl(V\rho V^*(T_b^q)^{(i)}\bigr)-\sum_{b\in S}\tr(\rho P_b^q)\Bigr|<\eps .
\]
\item[(iii)] For every record, the probability that it gives the answer $b$ to the question $q$ on $\sigma_b^q$ is less than $\frac1a+\gamma$ on average over all pairs $(q,b)\in Q\times[a]$ with equal weights.
\item[(iv)] For every record there are $q\in Q$, $b\in[a]$ and a pure preparation $\rho$ such that the direct test of $q$ on $\rho$ gives the answer $b$ with probability $1$, but the record gives it with probability less than $\frac1a+\gamma$. So the error of the record for the event $\{b\}$ is greater than $1-\frac1a-\gamma$.
\end{enumerate}
\end{theorem}

The spaces, the list, the encoding, the readouts and the preparations $\sigma_b^q$ are fixed before the record is chosen. In~(iv), $q$, $b$ and $\rho$ may depend on the record. The readout $T^q$ may depend on the question, but it is the same for all traces. We do not claim that the questions $P^q$ are different for different $q$. So the average in~(iii) is over the indices $q$.

\begin{theorem}\label{thm:guess}
Let $a\ge2$. For every family of questions with $a$ answers, the record with a single outcome and with $\lambda_q(b|k)=1/a$ for all $q$ and $b$ has an error of at most $1-\frac1a$ for all questions of the family, all preparations and all events.
\end{theorem}

\begin{proof}
Let $p\in[0,1]$ be the probability of $S$ in the direct test. The record gives an answer in $S$ with probability $|S|/a$. If $S=\emptyset$ or $S=[a]$, then both numbers are $0$ or both are $1$. Otherwise $\frac1a\le|S|/a\le1-\frac1a$, and hence $\bigl||S|/a-p\bigr|\le1-\frac1a$.
\end{proof}

\begin{corollary}\label{cor:sup}
Let $r,a\ge2$ and $\eps>0$. Consider all examples of a particle with a finite nonempty list of questions with $a$ answers and an encoding into traces such that every question can be read with an error of at most $\eps$ from at least $r$ traces. For each example take the infimum over all records of the largest error. The supremum of these numbers over all examples is $1-\frac1a$. No example attains it.
\end{corollary}

\begin{proof}
The supremum is at least $1-\frac1a$ by Theorem~\ref{thm:main}(iv) with $\gamma\to0$ and at most $1-\frac1a$ by Theorem~\ref{thm:guess}. In an example with a list of $h$ questions, choose $q'$ from the list at random with equal probabilities, carry out the direct test of $q'$ and write down $q'$ and its answer. When $q$ is revealed, give this answer if $q=q'$, and otherwise guess uniformly. In the notation of the last proof this record gives an answer in $S$ with probability $\frac1hp+(1-\frac1h)|S|/a$. Its error is $(1-\frac1h)\bigl||S|/a-p\bigr|\le(1-\frac1h)(1-\frac1a)$.
\end{proof}

In particular, let $a=2$, and suppose that $f(r,\eps)$ bounds the error of the best record for all particles and all finite lists of projections that can be read with error $\eps$ from $r$ traces. Then $f(r,\eps)\ge\frac12$ for all $r\ge2$ and $\eps>0$. For $\eps=0$ and $r\ge2$ there is always a record without error, as explained in the introduction.

\begin{remark}[Records with infinitely many outcomes]\label{rem:inf}
Theorem~\ref{thm:main} also holds for records given by a positive operator-valued measure $M$ on any measurable space and measurable functions $\lambda_q(b|\cdot)$. This is a standard reduction. For every map $\alpha\colon Q\to[a]$ let
\[
M'_\alpha=\int\prod_{q\in Q}\lambda_q(\alpha(q)|k)\,dM(k).
\]
These are finitely many positive semidefinite operators. Since $\sum_b\lambda_q(b|k)=1$, we have $\sum_\alpha M'_\alpha=I$ and $\sum_{\alpha(q)=b}M'_\alpha=\int\lambda_q(b|k)\,dM(k)$. So the record that writes down $\alpha$ and answers $\alpha(q)$ gives all answers with the same probabilities. This remark is not part of the formal verification in Section~\ref{sec:provenance}.
\end{remark}

\subsection*{Limits of the result}
The theorem is about one copy of the particle, classical storage, and traces that are read one at a time. It says nothing about the joint answers of several readers. The particle and the list depend on $r$, $a$, $\eps$ and $\gamma$. Their sizes are given in Remark~\ref{rem:sizes}, and the questions act on many qubits at once. So the theorem does not say what happens for light that is scattered by a real particle, for questions of a simple form, or for a particle of a given dimension, and it does not determine how many traces are needed to force a good record in a given dimension. The restriction to a list is essential. For example, two spin measurements of a qubit along perpendicular axes cannot both be read with small errors from two separate traces, since the errors of a joint measurement add up to at least $1-1/\sqrt2$~\cite[Proposition~10]{BH08}.

\section{A second-moment bound}\label{sec:moment}

Let $\F=\{0,1\}$ be the field with two elements and $\chi(u)=(-1)^u$ for $u\in\F$. For matrices $x$ and $y$ over $\F$ of the same size let $x\cdot y=\sum_{j,l}x_{jl}y_{jl}\in\F$. For a complex function $f$ on a finite set let $\|f\|^2=\sum_x|f(x)|^2$.

\begin{theorem}\label{thm:moment}
Let $n,a\ge1$ and $\ell\ge0$ be integers. Let $c\in\F^{n\times a}$ have a column with an odd number of ones. Then for all functions $f,g\colon\F^{n\times\ell}\to\C$
\[
2^\ell\sum_{p,v\in\F^{a\times\ell}}\Bigl|\sum_{x\in\F^{n\times\ell}}\overline{f(x)}\,g(x+cp)\,\chi(x\cdot cv)\Bigr|^2\le4^{a\ell}\,\|f\|^2\|g\|^2 .
\]
\end{theorem}

This inequality is not a contribution of this paper. Let first $a=1$, and let $B$ be the set of the ones in the column $c$. We regard $f$ and $g$ as vectors in the space of $n$ registers of $\ell$ qubits each. Then the sum over $x$ is $\ip f{O_Bg}$ up to a power of the imaginary unit, where $O$ is a tensor product of $\ell$ Pauli matrices or identity matrices and $O_B$ applies the same $O$ to each register in $B$. If $|B|$ is odd, then the operator $2^{-\ell}\sum_OO_B\otimes O_B$ is unitary by Gross, Nezami and Walter~\cite[Remark~3.9]{GNW21}. For $|B|=1$ it is the exchange of two registers, which is well known (see~\cite[Lemma~4.10]{CCHL22}). Since $|\ip f{O_Bg}|^2=\ip{f\otimes g}{(O_B\otimes O_B)(g\otimes f)}$, we get $\sum_O|\ip f{O_Bg}|^2\le2^\ell\|f\|^2\|g\|^2$, which is the case $a=1$. For $a>1$ we fix all rows of $p$ and $v$ except the one that belongs to the odd column. This only changes $f$ by signs and $g$ by a translation, and the case $a=1$ applies.

The inequality also follows from the work of Jerbi~\cite[Section~3.5]{Jer26}, who gives, for every fixed $B$ with $|B|$ odd, coordinates in which the operators $O_B$ act, up to signs, as $O$ on a single register and as the identity on the remaining degrees of freedom. Jerbi uses this to show that a classical record made from $m$ copies of a state of $\ell$ qubits loses almost all information about the sign of a random Pauli operator if $m$ is well below $\ell/2$. We give a direct proof, which is just as short.

\begin{proof}
Let $u\in\F^n$ be a column of $c$ with an odd number of ones, say the $k$th, so that $u\T u=1$. For $x\in\F^{n\times\ell}$ let $D(x)=x\T u\in\F^\ell$. For $s\in\F^\ell$ let $e(s)\in\F^{a\times\ell}$ be the matrix with $k$th row $s\T$ whose other rows are zero. Then $c\,e(s)=us\T$, and therefore
\begin{equation}\label{eq:De}
D(c\,e(s))=s\,u\T u=s,\qquad x\cdot c\,e(s)=D(x)\cdot s .
\end{equation}
Let $N=2^{a\ell}$, and fix $p$. We expand the square and sum over $v$ first. This gives
\[
\sum_v\Bigl|\sum_x\cdots\Bigr|^2=\sum_{x,x'}\overline{f(x)}f(x')\,g(x+cp)\overline{g(x'+cp)}\,K(x+x'),\qquad K(z)=\sum_v\chi(z\cdot cv).
\]
Clearly $|K(z)|\le N$. If $D(z)\ne0$, we choose $s$ with $D(z)\cdot s=1$. By~\eqref{eq:De}, the substitution $v\mapsto v+e(s)$ changes the sign of every term of $K(z)$, so $K(z)=0$. Hence the sum is at most
\[
N\sum_{D(x)=D(x')}|f(x)g(x'+cp)|\,|f(x')g(x+cp)|\le N\sum_{D(x)=D(x')}|f(x)|^2|g(x'+cp)|^2 ,
\]
where we have used $2\alpha\beta\le\alpha^2+\beta^2$ and the symmetry in $x$ and $x'$. Put $y=x'+cp$. The condition on the right becomes $D(cp)=D(x)+D(y)$. The map $p\mapsto D(cp)$ from $\F^{a\times\ell}$ to $\F^\ell$ is linear, and it is onto by~\eqref{eq:De}. So it takes every value for exactly $2^{-\ell}N$ matrices $p$. Summing over $p$, we get at most $2^{-\ell}N^2\sum_{x,y}|f(x)|^2|g(y)|^2$.
\end{proof}

\section{The construction}\label{sec:constr}

Let $t,\ell\ge1$ be integers, which we choose at the end, and let $n=rt$. We index the rows of our matrices by the set $J=[r]\times[t]$ of \emph{slots}. The block $J_i=\{i\}\times[t]$ belongs to trace $i$. Let $\one\in\F^J$ be the vector of ones and
\[
G=\{g\in\F^{J\times J}:g\T g=I,\ g\one=\one\}.
\]
This is a finite group. Left multiplication by $g\in G$ preserves the products $x\cdot y$. All permutation matrices are in $G$. If $w\in\F^J$ has an even number of ones, then
\begin{equation}\label{eq:gw}
g_w=I+ww\T\in G ,
\end{equation}
because $w\T w=0$ and $w\T\one=0$.

\emph{The particle.} Let $\Omega=\F^{J\times a}\times\F^{J\times\ell}$, and let $\C^\Omega$ have the orthonormal basis $\ket{y,x}$ with $(y,x)\in\Omega$. We call $y$ the marker and $x$ the data. The group $G$ acts on $\C^\Omega$ by the unitary operators $R_g\ket{y,x}=\ket{gy,gx}$. Let
\[
\cH=\{h\in\C^\Omega:R_gh=h\text{ for all }g\in G\}.
\]
These are the vectors whose coordinates are constant on the orbits of $G$ in $\Omega$. An operator on $\C^\Omega$ that commutes with all $R_g$ maps $\cH$ to $\cH$. If it is an orthogonal projection, then so is its restriction to $\cH$. The space $\cH$ is similar to a space that occurs in the work of Gross, Nezami and Walter~\cite{GNW21}. Their group of stochastic isometries consists of the elements of $G$ that preserve the number of ones of every vector modulo~$4$, and they show that it fixes all tensor powers of stabilizer states~\cite[Remark~4.12 and~(4.13)]{GNW21}.

\emph{The traces.} Let $\cB$ be the space with the basis $\ket{y,x}$, where $y\in\F^{t\times a}$ and $x\in\F^{t\times\ell}$. If we divide the rows into the blocks $J_i$, we get $\C^\Omega=\cB^{\otimes r}$. Let $V\colon\cH\to\cB^{\otimes r}$ be the inclusion. Permutations of the $r$ factors are permutations of the slots. They belong to $G$ and fix every vector in $\cH$.

\emph{The unitary operators.} Let $Q=\F^{a\times\ell}\times\F^{a\times\ell}$. For $q=(p,v)\in Q$ let
\begin{equation}\label{eq:W}
W_q\ket{z,x}=2^{-na/2}\sum_{y\in\F^{J\times a}}\chi(y\cdot z)\,\chi\bigl((x+yp)\cdot yv\bigr)\,\ket{y,x+yp}.
\end{equation}
This is a Walsh transform of the marker, followed by the map $\ket{y,x}\mapsto\chi((x+yp)\cdot yv)\ket{y,x+yp}$, which permutes the basis vectors and changes signs. So $W_q$ is unitary. It has two further properties. First, $W_q$ commutes with all $R_g$, because $g\in G$ preserves the products in~\eqref{eq:W} and $(gy)p=g(yp)$. Second, the products and sums in~\eqref{eq:W} can be computed row by row. So $W_q=U_q^{\otimes r}$, where the unitary operator $U_q$ on $\cB$ is given by the same formula with $t$ rows in place of $n$.

\emph{The questions and the readouts.} Let $e_1,\dots,e_a$ be the unit row vectors in $\F^{1\times a}$. For a marker $y$ and a nonempty set of slots, consider the following rule: the answer is $b$ if all rows of $y$ in this set are equal to $e_b$, and the answer is $1$ if there is no such $b$. Let $\varphi(y)$ be the answer for the set $J$ and $\varphi_i(y)$ the answer for the block $J_i$. Let $D_b$ be the projection onto the span of all $\ket{y,x}$ with $\varphi(y)=b$, and let
\[
P_b^q=W_qD_bW_q^*\big|_{\cH}.
\]
Let $\be_b=\one e_b$ be the marker all of whose rows are $e_b$. For $g\in G$ we have $g\be_b=\be_b$. So $\varphi(gy)=\varphi(y)$, and $D_b$ and $W_qD_bW_q^*$ commute with all $R_g$. Hence $P^q=(P^q_1,\dots,P^q_a)$ is a question on $\cH$. Similarly, let $T_b^q=U_qD_b'U_q^*$, where $D_b'$ is the projection onto the span of all $\ket{y,x}$ in $\cB$ for which the rule, applied to all $t$ rows of $y$, gives $b$. Then $T^q$ is a question on $\cB$. Since $W_q=U_q^{\otimes r}$,
\begin{equation}\label{eq:local}
(T_b^q)^{(i)}=W_qD_b^{(i)}W_q^* ,
\end{equation}
where $D_b^{(i)}$ is the projection onto the span of all $\ket{y,x}$ in $\C^\Omega$ with $\varphi_i(y)=b$.

\section{Each trace answers accurately}

\begin{lemma}\label{lem:read}
For all $q\in Q$, traces $i$, preparations $\rho$ on $\cH$ and events $S$, reading trace $i$ with $T^q$ has an error of at most $(a-1)(r-1)\,t\,2^{1-t}$.
\end{lemma}

\begin{proof}
We regard $\rho$ as an operator on $\C^\Omega$ that vanishes on $\cH^\perp$. Let $\pi(y)$ be the probability of the marker $y$ if the state $W_q^*\rho W_q$ is measured in the basis $\ket{y,x}$. By the definition of $P^q$ and by~\eqref{eq:local}, the direct test gives an answer in $S$ with probability $\pi(\varphi(y)\in S)$, and the reading of trace $i$ gives one with probability $\pi(\varphi_i(y)\in S)$. So the error is at most $\pi(\varphi_i(y)\ne\varphi(y))$. Since $R_g\rho R_g^*=\rho$ and $W_q$ commutes with $R_g$, we have $\pi(gy)=\pi(y)$ for all $g\in G$.

Let $\varphi_i(y)\ne\varphi(y)$. Then $b=\varphi_i(y)$ is not $1$. Otherwise $b'=\varphi(y)$ would not be $1$, so all rows of $y$ would be $e_{b'}$, and $\varphi_i(y)$ would be $b'$. So all rows of $y$ in $J_i$ are equal to $e_b$, and since $\varphi(y)\ne b$, there is a slot $j\notin J_i$ with $y_j\ne e_b$. Let $Z_{b,j}$ be the set of all $y$ with these properties for given $b$ and $j$. There are $(a-1)(r-1)t$ pairs $(b,j)$, and it suffices to show that $\pi(Z_{b,j})\le2^{1-t}$.

Let $A\subseteq J_i$ be a set with an odd number of elements, and let $w\in\F^J$ be the indicator vector of $A\cup\{j\}$. Then $g_w\in G$ by~\eqref{eq:gw}. For $y\in Z_{b,j}$ we have $w\T y=e_b+y_j\ne0$, since $|A|$ is odd. So $g_wy=y+w(w\T y)$ arises from $y$ by adding $e_b+y_j$ to the rows in $A\cup\{j\}$. The rows of $g_wy$ in $A$ are equal to $y_j\neq e_b$, and the other rows in $J_i$ are still $e_b$. Thus $A$ is determined by $g_wy$, and the sets $g_wZ_{b,j}$ for different $A$ are disjoint. There are $2^{t-1}$ of them, and by invariance each has probability $\pi(Z_{b,j})$. So $2^{t-1}\pi(Z_{b,j})\le1$.
\end{proof}

\section{No record is much better than guessing}

Let $E_b$ be the projection onto the span of the vectors $\ket{\be_b,x}$ with $x\in\F^{J\times\ell}$. It commutes with all $R_g$, because $g\be_b=\be_b$. So
\[
S_b^q=W_qE_bW_q^*\big|_{\cH}
\]
is an orthogonal projection on $\cH$. Since $W_q$ maps $\cH$ onto itself, its rank is the dimension of $E_b\cH$. This is the number $R\geq1$ of orbits of $G$ in $\F^{J\times\ell}$, which does not depend on $q$ and $b$. We put
\[
\sigma_b^q=\tfrac1R\,S_b^q .
\]
We have $E_b\le D_b$, because $\varphi(\be_b)=b$. So the range of $S_b^q$ is contained in the range of $P_b^q$. This proves Theorem~\ref{thm:main}(i).

\begin{lemma}\label{lem:hide}
{\rm(a)} $\dim\cH\le2^{na}R$.

{\rm(b)} For every positive semidefinite operator $M$ on $\cH$ and every $b\in[a]$,
\[
\frac1{|Q|}\sum_{q\in Q}\bigl|\tr\bigl(M(S_b^q-S_1^q)\bigr)\bigr|\le2^{1-\ell/2}\,\tr M .
\]
\end{lemma}

\begin{proof}
(a) The dimension of $\cH$ is the number of orbits of $G$ in $\Omega$. We map the orbit of $(y,x)$ to the orbit of $x$. If we fix an element $x_0$ of an orbit in $\F^{J\times\ell}$, then every orbit that is mapped to it contains an element $(y,x_0)$. There are only $2^{na}$ matrices $y$.

(b) By the spectral theorem, $M$ is a sum of operators $\ket h\langle h|$ with $h\in\cH$, and $\tr M$ is the sum of the numbers $\|h\|^2$. So it suffices to prove the inequality for $M=\ket h\langle h|$. Let $q=(p,v)$ and $h_y(x)=h(y,x)$. By~\eqref{eq:W},
\[
\langle h|W_q\ket{\be_b,x'}=2^{-na/2}\sum_y\chi(y\cdot\be_b)\,\chi\bigl((x'+yp)\cdot yv\bigr)\,\overline{h_y(x'+yp)} .
\]
The sum over $x'$ of the squared absolute values is $\ip h{S_b^qh}$. We write it as a sum over $x'$, $y$ and $y'$ and put $c=y+y'$ and $x=x'+yp$. Then $x'+y'p=x+cp$, and
\[
(x'+yp)\cdot yv+(x'+y'p)\cdot y'v=x\cdot cv+cp\cdot y'v .
\]
So we get
\[
\ip h{S_b^qh}=2^{-na}\sum_{y,y'}\chi(c\cdot\be_b)\,\chi(cp\cdot y'v)\sum_x\overline{h_y(x)}\,h_{y'}(x+cp)\,\chi(x\cdot cv).
\]
The number $c\cdot\be_b\in\F$ is the parity of the $b$th column of $c$. So in the difference of this formula for $b$ and for $1$, the terms with $c\cdot\be_b=c\cdot\be_1$ cancel. For all other pairs $(y,y')$ the matrix $c$ has a column with an odd number of ones. By Theorem~\ref{thm:moment} and the Cauchy--Schwarz inequality, the average over all $q=(p,v)$ of the absolute value of the sum over $x$ is then at most $2^{-\ell/2}\|h_y\|\|h_{y'}\|$. Therefore
\[
\frac1{|Q|}\sum_q\bigl|\ip h{(S_b^q-S_1^q)h}\bigr|\le2^{-na}\cdot2\cdot2^{-\ell/2}\Bigl(\sum_y\|h_y\|\Bigr)^2\le2^{1-\ell/2}\|h\|^2 ,
\]
because there are $2^{na}$ markers $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We choose $t$ such that $(a-1)(r-1)t2^{1-t}<\eps$, and then $\ell$ such that $2^{1+rta-\ell/2}\le\gamma$. By Section~\ref{sec:constr} and Lemma~\ref{lem:read}, it remains to prove~(iii) and~(iv). Consider a record $(M_k)$, $\lambda$, and let
\[
s(q,b)=\sum_k\lambda_q(b|k)\tr(\sigma_b^qM_k)
\]
be the probability that it gives the answer $b$ to $q$ on $\sigma_b^q$. Since $0\le\lambda_q(b|k)\le1$, we have
\[
s(q,b)\le\sum_k\lambda_q(b|k)\tr(\sigma_1^qM_k)+\frac1R\sum_k\bigl|\tr\bigl(M_k(S_b^q-S_1^q)\bigr)\bigr| .
\]
For fixed $q$, the first terms on the right add up to $\sum_k\tr(\sigma_1^qM_k)=1$ if we sum over $b$. The second term is $0$ for $b=1$. For the other $b$, its average over $q$ is at most $2^{1-\ell/2}\frac1R\sum_k\tr M_k=2^{1-\ell/2}\frac{\dim\cH}R\le2^{1+na-\ell/2}\le\gamma$ by Lemma~\ref{lem:hide}. Hence
\[
\frac1{|Q|a}\sum_{q\in Q}\sum_{b\in[a]}s(q,b)\le\frac1a+\frac{a-1}a\,\gamma<\frac1a+\gamma .
\]
This is~(iii). So there are $q$ and $b$ with $s(q,b)<\frac1a+\gamma$. Let $z_1,\dots,z_R$ be an orthonormal basis of the range of $S_b^q$. Then $\sigma_b^q$ is the average of the pure preparations $\ket{z_m}\langle z_m|$. The probability that the record gives the answer $b$ depends linearly on the preparation. So for one of them it is less than $\frac1a+\gamma$. The direct test of $q$ on this preparation gives $b$ with probability $1$, because $z_m$ is in the range of $P_b^q$. This proves~(iv).
\end{proof}

\begin{remark}[Sizes]\label{rem:sizes}
In this construction every trace consists of $t(a+\ell)$ qubits, $\dim\cH\le2^{rt(a+\ell)}$, and $|Q|=4^{a\ell}$. For fixed $a$ and $\gamma$ and for $\eps\le\frac12$ we can take $t$ of order $\log(r/\eps)$ and $\ell$ of order $rt$. So the particle fits into a number of qubits of order $(r\log(r/\eps))^2$. These sizes are not part of the formal statement.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:main}, \ref{thm:guess} and~\ref{thm:moment} and Corollary~\ref{cor:sup} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statements are called \texttt{many\_traces}, \texttt{guessing} and \texttt{shift\_phase\_moment}, in the namespace \texttt{ManyTraces}. Corollary~\ref{cor:sup} is \texttt{traces\_supremum} in the namespace \texttt{TracesSupremum}. They have no hypotheses besides those stated here, and the proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.\par}

The formal statements differ from the theorems and the corollary only in form. The spaces are $\C^I$ and $\C^B$ with finite index sets $I$ and $B$, and $V$ is a matrix with $V^*V=I$. In Theorem~\ref{thm:main} its entries do not change if the $r$ parts of the row index are permuted. The average in~(iii) is written as a sum, and both sides are multiplied by $|Q|a$. In \texttt{shift\_phase\_moment} the rows and columns are indexed by arbitrary finite sets. In \texttt{guessing} the space may be zero, but then there are no preparations. In \texttt{traces\_supremum} the encoding may have any number $n\ge r$ of traces, without a symmetry. The traces from which a question can be read may depend on the question, and the readout may differ from trace to trace. The largest error is written as a supremum. It is a maximum by compactness, which is not part of the formal statement. The last sentence of the corollary is a strict inequality for every example. The formal proof of Theorem~\ref{thm:main} uses the same construction with cruder estimates and other constants. Lemmas~\ref{lem:read} and~\ref{lem:hide} in the form given here, Remarks~\ref{rem:inf} and~\ref{rem:sizes}, the paragraph after Corollary~\ref{cor:sup}, and the arguments in the introduction, among them the answer to B\'eny's question and the qubit example, have not been formalized. The same holds for the comparison with earlier work. The files are at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper. The preprint~\cite{Pet26}, on statistical tests that adapt to an unknown smoothness, gave only the idea.
\item In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question. Both found that the answer is no, by different constructions. The one of GPT-6.3 Astra covered any number of answers. The one of Claude Opus 5.6 was for two answers. It used a space of symmetric states like $\cH$ and gave the bound on average over the list. The two models then checked each other's results, and each combined them into a theorem for any number of answers.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, with the questions used in this paper. GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, including the forms of Lemmas~\ref{lem:read} and~\ref{lem:hide} given here, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statement of Corollary~\ref{cor:sup} and the Lean proof of it, and GPT-6.2 Sol criticized the statement. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} in searches through December 31, 2026, but those searches were not exhaustive. Theorem~\ref{thm:guess} is elementary, and Theorem~\ref{thm:moment} follows from known results, as explained in Section~\ref{sec:moment}. We have read only the relevant parts of the longer papers that we cite. The Zenodo record 24956568, ``When output measurements decide quantum channel compatibility'', which may contain related results, is no longer available. We would be glad to hear of any work that we missed.

\end{document}